\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={The path has the most zero forcing sets of every size},
  pdfauthor={Yoshitsugu Kojima}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}

\newcommand{\CommitHash}{1b13e0a8309951f6c765f33dde2c9db6c71f36c7}
\newcommand{\PalomarID}{PALOMAR-2026-12-25-000236}

\begin{document}

\title{The path has the most zero forcing sets of every size}
\author{Yoshitsugu Kojima}
\thanks{ORCID: \href{https://orcid.org/0009-0001-7629-4055}{0009-0001-7629-4055}.
The proofs and the text were generated primarily by AI systems; see Section~\ref{sec:production}.}
\date{25 December 2026}

\begin{abstract}
Let $z(G;k)$ be the number of zero forcing sets of size $k$ of a finite simple graph $G$. We prove
that $z(G;k)\le z(P_n;k)$ for every graph $G$ with $n$ vertices and every $k$, where $P_n$ is the
path. This was conjectured by Boyer, Brimkov, English, Ferrero, Keller, Kirsch, Phillips and
Reinhart. It implies a conjecture of Curtis, Gan, Haddock, Lawrence and Spiro: if every vertex is
coloured independently with probability $p$, the path maximizes the probability of obtaining a zero
forcing set, and for $0<p<1$ it is the only maximizer. If all degrees of $G$ are at least two, we
obtain the stronger bound $z(G;k)\le\binom nk-\binom{n-k}k$. The proof is an induction for
multigraphs in which some edges lead to permanently white outside vertices. The main results have
been formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Colour the vertices of a finite simple graph $G$ blue or white. A blue vertex with exactly one white
neighbour may turn that neighbour blue. A set of vertices is a \emph{zero forcing set} if, starting
with exactly these vertices blue, all vertices can be turned blue. Let $z(G;k)$ be the number of
zero forcing sets of size $k$, and let $P_n$ be the path with $n$ vertices. Binomial coefficients
$\binom ab$ with $a<b$ are zero.

\begin{theorem}\label{thm:main}
Let $G$ be a graph with $n\ge1$ vertices. Then $z(G;k)\le z(P_n;k)$ for all $0\le k\le n$.
\end{theorem}

For $n\ge2$ one has $z(P_n;k)=\binom nk-\binom{n-k-1}k$ \cite[Proposition~5]{Boyer}; see also
\eqref{eq:DP} below. The proof gives more when there are no vertices of degree $0$ or $1$.

\begin{theorem}\label{thm:mindeg}
Let $G$ be a graph with $n\ge1$ vertices, all of degree at least two. Then
\[
 z(G;k)\le\binom nk-\binom{n-k}k\qquad(0\le k\le n).
\]
\end{theorem}

For $0\le p\le1$ let $Z_G(p)$ be the probability that a random set of vertices, containing each vertex
independently with probability $p$, is a zero forcing set of $G$.

\begin{corollary}\label{cor:prob}
Let $G$ be a graph with $n\ge1$ vertices and let $0\le p\le1$. Then $Z_G(p)\le Z_{P_n}(p)$, with
equality if and only if $p\in\{0,1\}$ or $G\cong P_n$.
\end{corollary}

\begin{proof}
We have $Z_G(p)=\sum_k z(G;k)p^k(1-p)^{n-k}$, so the inequality follows from
Theorem~\ref{thm:main}. For $p=0$ and $p=1$ both sides are $0$ and $1$, respectively. Suppose
$0<p<1$ and $G\not\cong P_n$; then $n\ge2$. We claim that $z(G;1)=0$. If a single vertex $v_1$ is a
zero forcing set, let $v_1,v_2,\dots,v_n$ be the order in which the vertices become blue. There is
always one force at a time, and inductively $v_i$ is forced by $v_{i-1}$: a vertex $v_j$ with
$j<i-1$ has already forced its only white neighbour $v_{j+1}$, so it has no white neighbour left.
When $v_i$ forces $v_{i+1}$ it has no other neighbour among the later vertices. Hence $G$ is the path
$v_1v_2\cdots v_n$, a contradiction. Since $z(P_n;1)\ge1$, the terms with $k=1$ give strict
inequality.
\end{proof}

\begin{example}
For $n=4$, the numbers $z(G;1),\dots,z(G;4)$ are $2,6,4,1$ for the path, $0,4,4,1$ for the
cycle, and $0,3,4,1$ for the star. The bound of Theorem~\ref{thm:mindeg} is $1,5,4,1$.
\end{example}

\subsection*{Earlier results}
Theorem~\ref{thm:main} is Conjecture~2 of Boyer et al.~\cite{Boyer}, who proved it for graphs with a
Hamiltonian path \cite[Proposition~19]{Boyer}. Curtis et al.\ state the same inequality as
\cite[Conjecture~1.5]{Curtis} and the statement of Corollary~\ref{cor:prob} as
\cite[Conjecture~1.2]{Curtis}. They proved the probabilistic statement for trees with sufficiently
many vertices, and the inequality for all $k$ when the minimum degree is at least
$\log_2 n+2\log_2\log_2 n$. Menon and Singh \cite{MenonSingh} proved the conjecture for outerplanar
graphs, which include all trees, and for threshold graphs. German \cite{German} proved it for
distance-hereditary graphs and for connected graphs whose canonical split decomposition has only
prime bags of order at most six. Oh \cite{Oh} announces further classes defined by split decompositions,
with a partial formalization in Lean.

\subsection*{Outline}
We count the sets that are \emph{not} zero forcing. Such a set lies in a proper subset in which no
vertex has exactly one white neighbour. Fixing one vertex to be white, we delete it and remember its
edges as \emph{pins} at its neighbours. Section~\ref{sec:pins} states the \emph{boundary lemma}, three
lower bounds for the resulting counting polynomials in terms of the independence polynomials of paths
and cycles, and Section~\ref{sec:reduction} deduces the theorems from it.
Sections~\ref{sec:onepin}--\ref{sec:last} prove the boundary lemma by induction on the number of
vertices. In a minimal counterexample every vertex of degree two without a pin lies in a triangle
attached by one edge (Section~\ref{sec:simplify}). Removing such a triangle and applying induction
directly loses a term $t^3I_{d-3}$; Section~\ref{sec:deficit} recovers it by double counting pairs
of sets of consecutive sizes. The rest of the proof follows the attached triangles to an end of the
graph.

\section{Graphs with pins}\label{sec:pins}

For polynomials $U,V$ in $t$ we write $U\succeq V$ if every coefficient of $U-V$ is nonnegative. This
relation is preserved by addition and by multiplication with polynomials with nonnegative coefficients.
Let
\begin{gather*}
 F=1+t,\qquad I_0=1,\quad I_1=F,\quad I_j=I_{j-1}+tI_{j-2}\ (j\ge2),\\
 C_1=1,\quad C_2=1+2t,\quad C_j=C_{j-1}+tC_{j-2}\ (j\ge3),\qquad C=C_3=1+3t.
\end{gather*}
Here $I_j$ is the independence polynomial of $P_j$, and $C_j$ is that of the cycle with $j$ vertices
when $j\ge3$. Counting independent sets and an easy induction give, for $j\ge1$ in the second
statement and $a,b\ge0$ in the third,
\begin{equation}\label{eq:basic}
 [t^k]I_j=\binom{j-k+1}k,\qquad I_j\succeq C_j\succeq I_{j-1},\qquad I_aI_b\succeq I_{a+b}.
\end{equation}
The last relation says that deleting an edge of a path does not destroy independent sets. In
particular $F^a\succeq I_a$. Distinguishing whether an inner vertex of a path is used gives
\begin{equation}\label{eq:split}
 I_{a+b+1}=I_aI_b+tI_{a-1}I_{b-1}\qquad(a,b\ge1),
\end{equation}
and applying the recursion repeatedly gives
\begin{equation}\label{eq:threestep}
 I_{j+3}=C\,I_j+t^3I_{j-3}\qquad(j\ge3).
\end{equation}

Let $X$ be a finite multigraph without loops. Each vertex $u$ also carries a number $b_u\ge0$ of
\emph{pins}, which we regard as edges from $u$ to outside vertices that are always white. The outside
vertices are not counted as vertices of $X$ and never belong to a set considered below. The
\emph{total degree} of $u$ is its degree, with multiplicity, plus $b_u$. A vertex is \emph{pinned} if
$b_u\ge1$ and \emph{pin-free} otherwise. For $S\subseteq V(X)$, regarded as the set of blue vertices,
and $u\in S$, let $\omega_S(u)=b_u+e_X(u,V(X)\setminus S)$ be the number of edges from $u$ to white
vertices. We call $S$ \emph{stopped} if $\omega_S(u)\ne1$ for all $u\in S$. A set
$B\subseteq V(X)$ is \emph{admissible} if it is contained in a stopped set, and we put
\[
 J_X=\sum_{B\text{ admissible}}t^{|B|}.
\]
Each admissible set is counted once, however many stopped sets contain it. The following facts are
used throughout.
\begin{itemize}
\item Subsets of admissible sets are admissible.
\item $J$ is multiplicative over connected components. If $X$ has no pins, then $V(X)$ is stopped and
 $J_X=F^{|V(X)|}$.
\item If $S$ and $S'$ are stopped, so is $S\cap S'$. For $u\in S\cap S'$, the set of edges
 from $u$ to white vertices with respect to $S\cap S'$ is the union of the corresponding sets for $S$ and $S'$; if the union
 had exactly one element, so would one of the two sets.
\end{itemize}

\subsection*{Fixing colours}
Let $a$ be a vertex. The admissible sets that lie in a stopped set not containing $a$ are exactly the
admissible sets of the pinned graph obtained by \emph{fixing $a$ white}: delete $a$ and add
to each neighbour as many pins as it had edges to $a$. This does not change the total degree of the
remaining vertices. None of these sets contains $a$, so they are disjoint from the sets that do
contain $a$, for which we say that $a$ is \emph{initially blue}; the latter carry a factor $t$. Thus ``white'' and ``blue'' refer to a stopped set containing the
admissible set under consideration, and ``initially blue'' to the admissible set itself. If $a$ is blue, we
delete it without adding pins, and check separately that $\omega(a)\ne1$. Thus a lower bound for
$J_X$ is obtained by adding a lower bound for the case that $a$ is white and $t$ times a lower bound
for the case that $a$ is initially blue.

\begin{proposition}[Boundary lemma]\label{prop:boundary}
Let $X$ be a connected multigraph with pins, with $n\ge1$ vertices, all of total degree at least two.
\begin{itemize}
\item[(A)] If $X$ has at least two pins, then $J_X\succeq I_n$.
\item[(B)] If $X$ has exactly one pin, then $J_X\succeq C_n$.
\item[(S)] If $X$ has exactly one pin, is simple, and every pin-free vertex of degree two
 is a cut vertex, then $J_X\succeq I_n$.
\end{itemize}
\end{proposition}

The stronger bound in (S) does not hold in general under (B): a triangle with one pin has $J=1+3t=C_3$, while
$I_3=1+3t+t^2$. In (A) equality holds for a path with one pin at each end.

\section{Proof of the theorems from the boundary lemma}\label{sec:reduction}

Let $G$ be a simple graph with $n$ vertices and no pins. A set $B$ is not a zero forcing set if and only
if it lies in a stopped set $S\ne V(G)$. Indeed, if the process starting from $B$ gets stuck, the final
blue set is such an $S$; and no vertex outside a stopped set $S\supseteq B$ can be the first to be
forced. Let
\[
 D_G=\sum_{k=0}^n\left(\binom nk-z(G;k)\right)t^k
\]
be the generating polynomial of the sets that are not zero forcing. A set of vertices of $P_n$ fails
to be zero forcing exactly if it contains neither an end vertex nor two adjacent vertices. Hence
\begin{equation}\label{eq:DP}
 D_{P_n}=I_{n-2}\quad(n\ge2),\qquad\text{that is,}\qquad z(P_n;k)=\binom nk-\binom{n-k-1}k .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:mindeg}]
The claim is $D_G\succeq I_{n-1}$ by \eqref{eq:basic}. If $G$ is connected, let $a$ be a leaf of a spanning tree.
Fixing $a$ white gives a connected graph with $n-1$ vertices, at least two pins, and total degrees at
least two. Its admissible sets lie in stopped sets of $G$ that do not contain $a$, so they are not zero
forcing. By (A), $D_G\succeq I_{n-1}$. In general let $H$ be a component of $G$ with $m$ vertices. A set
fails for $G$ if its intersection with $H$ fails for $H$, so
$D_G\succeq I_{m-1}F^{n-m}\succeq I_{n-1}$.
\end{proof}

The next inequality is due to Menon and Singh \cite[Lemma~3.1]{MenonSingh}. We include a proof.

\begin{lemma}\label{lem:leaf}
Let $x$ be a leaf of a graph $G$ with at least three vertices, and let $v$ be its neighbour. Then
$D_G\succeq D_{G-x}+t\,D_{G-\{x,v\}}$.
\end{lemma}
\begin{proof}
If $B$ fails for $G-x$ and lies in the proper stopped set $S$, then $B$ fails for $G$: use $S$ if
$v\notin S$, and $S\cup\{x\}$ if $v\in S$. These sets do not contain $x$. Now let $T$ fail for
$G'=G-\{x,v\}$. If $T\cup\{v\}$ fails for $G-x$, then by the same argument
$T\cup\{v,x\}$ fails for $G$, hence so does $T\cup\{x\}$, and we assign $T\cup\{x\}$ to $T$. Suppose
that $T\cup\{v\}$ does not fail for $G-x$, and let $W\supseteq T$ be a proper stopped set of $G'$. Then $v$
has a neighbour in $V(G')\setminus W$, since otherwise $W\cup\{v\}$ would be a proper stopped set of $G-x$.
In $G$ the vertex $x$ is a second neighbour of $v$ outside $W\cup\{v\}$, so $W\cup\{v\}$ is stopped in $G$, and
$T\cup\{v\}$ fails for $G$; we assign it to $T$. The sets assigned to different $T$ are different. They are also
different from the sets found first, since they contain $x$ or do not fail for $G-x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The case $n=1$ is trivial. For $n\ge2$ we show $D_G\succeq I_{n-2}$ by induction on $n$. If $G$ has an isolated
vertex, all sets avoiding it fail and $D_G\succeq F^{n-1}\succeq I_{n-2}$. If $G$ is
disconnected without isolated vertices, a component with $m<n$ vertices gives
$D_G\succeq I_{m-2}F^{n-m}\succeq I_{n-2}$. Let $G$ be connected. For $n=2$ it is a path. If all degrees
are at least two, then $D_G\succeq I_{n-1}\succeq I_{n-2}$ by the previous proof. Otherwise $n\ge3$ and $G$ has a leaf, and
we use Lemma~\ref{lem:leaf}. For $n=3$ it gives $D_G\succeq I_0+t=I_1$, because the empty set fails
for a single vertex. For $n\ge4$ it gives $D_G\succeq I_{n-3}+tI_{n-4}=I_{n-2}$.
\end{proof}

It remains to prove Proposition~\ref{prop:boundary}.

\section{The induction, and statement (S)}\label{sec:onepin}

We prove (A), (B) and (S) simultaneously by induction on $n$. For given $n$ we first prove (S), using
(A) and (S) for fewer vertices, and then (A) and (B), using also (S) for $n$ vertices. If $n=1$, there
are at least two pins, the whole graph is stopped, and $J_X=F=I_1$. The empty graph has $J=1=I_0$. Let
$n\ge2$, and suppose that the proposition holds for fewer vertices. When we apply it to several
components we multiply the bounds and use $I_aI_b\succeq I_{a+b}$ without further mention. We will
often say that ``(A) or (S) applies'': this means that there is at least one pin and that, if there is
only one, the hypotheses of (S) hold.

\begin{proof}[Proof of (S)]
Let $v$ be the pinned vertex.

\emph{Case 1: there is a pin-free vertex $x$ of degree two.} It is a cut vertex, and $X-x$ has two
components, with $a$ and $b$ vertices, each containing one neighbour of $x$. We consider $x$ white, and
$x$ initially blue with both neighbours white, so that $\omega(x)=2$. In both cases the total degrees of the
remaining vertices are unchanged, and every remaining component contains a pin. A remaining vertex
$u$ that is pin-free of degree two still has both its neighbours; they are in different
components of $X-u$, so $u$ is a cut vertex of its component. Hence (A) or (S) applies to each
component, and by \eqref{eq:split}
$J_X\succeq I_aI_b+tI_{a-1}I_{b-1}=I_n$.

\emph{Case 2: every pin-free vertex has degree at least three, and $v$ has degree one.} Let $w$ be the
neighbour of $v$. We consider $v$ white, and $v$ initially blue with $w$ white, so that $\omega(v)=2$. Total degrees
are unchanged, every remaining component contains a pin, and there is no pin-free vertex of degree two.
Hence $J_X\succeq I_{n-1}+tI_{n-2}=I_n$.

\emph{Case 3: every pin-free vertex has degree at least three, and $v$ has degree at least two.} If $v$ is
white, (A) or (S) applies to every component of $X-v$ as before and gives $I_{n-1}$. Let $v$ be initially
blue. Choose a component $K$ of $X-v$ and a neighbour $w\in K$ of $v$, not a cut vertex of $K$ if possible,
and let $w$ be white. Then $\omega(v)\ge2$. The other components of $X-v$ have no pins, so they may be
entirely blue. A vertex of $K-w$ loses at most one from its total degree, which was at least three.

If $w$ is not a cut vertex of $K$, then $K-w$ is connected. It is nonempty and receives at least two pins from $w$,
because $w$ has degree at least three in the simple graph $X$. So (A) applies. If every neighbour of
$v$ in $K$ is a cut vertex of $K$, then every component of $K-w$ has a pin from $w$. Let $u$ be a
pin-free vertex of degree two in such a component. Then $u$ is adjacent to $v$ but not to $w$, so $u$ is a cut vertex of $K$ of
degree two in $K$, and it separates its two neighbours in $K$ and therefore also in the component of
$K-w$. So (A) or (S) applies. In all cases $J_X\succeq I_{n-1}+tI_{n-2}=I_n$.
\end{proof}

\section{Simplifying a counterexample}\label{sec:simplify}

From now on, let $X$ be a counterexample to (A) or (B) with $n\ge2$ vertices. Among all such
counterexamples with $n$ vertices we choose one with the fewest edges, counted with multiplicity but without the pins, and among these one with
the fewest pins. Statement (S) holds for $n$ vertices.

\begin{lemma}\label{lem:simple}
$X$ is a simple graph and every vertex has at most one pin.
\end{lemma}
\begin{proof}
Let $u,v$ be joined by $m\ge2$ edges. Suppose first that both have total degree at least three. Delete
one of these edges. If a set $S$ is stopped in the new graph and contains $u$ but not $v$, then
$\omega_S(u)\ge m-1\ge1$, hence $\omega_S(u)\ge2$ in the new graph, and this remains true in
$X$. So $S$ is stopped in $X$, and the new graph is a counterexample with fewer edges, a contradiction.

Otherwise one of them, say $u$, has total degree two. Then $m=2$ and $u$ is pin-free with no other edges.
The total degree of $v$ is at least three, since otherwise $X$ would consist of $u$ and $v$ and have no pin. Replace the
double edge by a single edge and add a pin at $u$. All total degrees are still at least two. In
$X$ we always have $\omega_S(u)\in\{0,2\}$, and for $v$ we argue as before, so sets stopped in
the new graph are stopped in $X$. The new graph has at least two pins and fewer edges, so (A) holds for
it, and $J_X\succeq I_n\succeq C_n$, a contradiction.

If only one vertex is pinned and has at least two pins, then $V(X)$ is stopped and
$J_X=F^n\succeq I_n$. If several vertices are pinned and one has at least two pins, keep only one pin at it. Its
total degree is still at least two, as $X$ is connected and $n\ge2$. If it is blue in a stopped set of the new graph, it has
a white neighbour, so the set is stopped in $X$. There are still at least two pins, so this contradicts the choice of $X$.
\end{proof}

\begin{lemma}\label{lem:contract}
Let $v$ be a pin-free vertex of degree two with neighbours $x\ne y$. Let $H$ arise from $X-v$ by
adding an edge $xy$, and let $K$ arise from $X$ by contracting $\{x,v,y\}$ to one vertex $w$, deleting loops and
keeping all other edges and all pins. Then $J_X\succeq J_H+tJ_K$.
\end{lemma}
\begin{proof}
Fix $T\subseteq V(X)\setminus\{x,v,y\}$. We compare the contributions of the sets whose part outside $\{x,v,y\}$ is
$T$, and write $T+x$ for $T\cup\{x\}$, and so on.

If a set $T'\subseteq T+x+y$ is admissible in $H$, it is admissible in $X$: from a stopped set of $H$ we
obtain one of $X$ by adding $v$ if and only if both $x$ and $y$ are blue. If exactly one of them is blue, the
edge from it to $v$ replaces the added edge $xy$. These sets do not contain $v$. We have to find further
admissible sets of $X$ that account for the contribution of $tJ_K$.

If $T$ is not admissible in $K$, nothing is needed. If $T$ is admissible in $K$ but $T+w$ is not,
take a stopped set of $K$ that contains $T$; it does not contain $w$. In $X$ let $x,y$ be white and $v$ blue. This
shows that $T+v$ is admissible, which gives the required term $t$ (times $t^{|T|}$).

Let $T+w$ be admissible in $K$; now we need $t+t^2$. If $T+x+y$ is admissible in $H$, then all
eight sets $T\cup Z$ with $Z\subseteq\{x,v,y\}$ are admissible in $X$, and
$(1+t)^3\succeq(1+t)^2+(t+t^2)$. Suppose that $T+x+y$ is not admissible in $H$. Let $S\ni w$ be a
stopped set of $K$ containing $T$, and let $i$ and $j$ be the numbers of edges from $x$ and $y$,
respectively, to vertices outside $\{x,v,y\}$ that are white with respect to $S$, pins included. Then $i+j\ne1$. If $i=0$ or $j=0$, then neither is
$1$, and $(S\setminus\{w\})+x+y$ is stopped in $H$, a contradiction. So $i,j\ge1$. Hence in $X$ we may take $x$
and $y$ blue and $v$ white, and $T+x+y$ is admissible in $X$. This gives $t^2$. If one of $T+x$, $T+y$ is
not admissible in $H$, it gives $t$, since it is admissible in $X$. If both are admissible in $H$, let
$S_x\supseteq T+x$ and $S_y\supseteq T+y$ be stopped sets of $H$. Then $y\notin S_x$ and $x\notin S_y$, so
$S_x\cap S_y$ is a stopped set of $H$ that contains $T$ but neither $x$ nor $y$. Adding $v$ gives a stopped set of $X$,
and $T+v$ is admissible. This gives $t$.
\end{proof}

A \emph{pendant triangle} is a triangle $\{x,y,z\}$ in $X$ such that $x,y,z$ are pin-free, $y$ and $z$ have
degree two, and $x$ has degree three. The third neighbour $r$ of $x$ is its \emph{attachment vertex}.

\begin{lemma}\label{lem:pendant}
Every pin-free vertex of degree two of $X$ is one of the two vertices of degree two of a pendant triangle.
\end{lemma}
\begin{proof}
Let $v$ be such a vertex and use the notation of Lemma~\ref{lem:contract}. The graphs $H$ and $K$ are
connected and have as many pins as $X$. In $H$ all total degrees are as in $X$, and so are those of the vertices of $K$ other than $w$. If the total
degree of $w$ in $K$ is at least two, then induction gives $J_X\succeq I_{n-1}+tI_{n-2}=I_n$ or
$J_X\succeq C_{n-1}+tC_{n-2}=C_n$, a contradiction. The total degree of $w$ is $d(x)+d(y)-2$ if
$x,y$ are not adjacent and $d(x)+d(y)-4$ if they are, where $d$ denotes total degree in $X$. So $x,y$ are adjacent
and $d(x)+d(y)\le5$. If $d(x)=d(y)=2$, then $X$ is a triangle without pins, which is excluded. Hence one of them has total degree
two and the other three. If the latter has a pin, then $X$ is a triangle with one pin, and
$J_X\succeq1+3t=C_3$ because each single vertex is a stopped set. Otherwise we have a pendant triangle.
\end{proof}

\begin{lemma}\label{lem:notriangle}
$X$ has a pendant triangle.
\end{lemma}
\begin{proof}
Otherwise there is no pin-free vertex of degree two. If $X$ has only one pin, then (S) contradicts the
choice of $X$. So there are at least two pinned vertices. Take a spanning tree and its smallest subtree
containing all pinned vertices, and let $v$ be a leaf of the subtree; then $v$ is pinned. All other pinned vertices lie in one component $K$ of
$X-v$.

If $v$ is white, then $K$ has at least two pins, and the other components of $X-v$ have pins from $v$ and
no pin-free vertices of degree two. We get $I_{n-1}$. If $v$ is initially blue, choose a pinned vertex
$a\in K$, and among the neighbours of $v$ in $K$ let $w$ be one at maximum distance from $a$ in $K$. Let $w$ be white; then
$\omega(v)\ge2$. The components of $X-v$ other than $K$ may be entirely blue. Every neighbour of $v$ in $K-w$ lies in the
component of $K-w$ that contains $a$, since a shortest path in $K$ from it to $a$ does not pass through $w$. (If $w=a$,
there is no other neighbour of $v$ in $K$.) That component contains the pin at $a$ and a pin from $w$. Its vertices lose at most one
from their total degree, and those that lose one had total degree at least three: a pinned vertex adjacent only to $v$ would be a
component of $X-v$ by itself. So (A) applies. The other components of $K-w$ lose nothing and have a
pin from $w$, so (A) or (S) applies. Hence $J_X\succeq I_{n-1}+tI_{n-2}=I_n$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:attach}
An attachment vertex is not a pin-free vertex of degree two, and it does not belong to a pendant triangle.
\end{lemma}
\begin{proof}
Let $r$ be attached to the pendant triangle $\{x,y,z\}$ through $x$. If $r$ were pin-free of degree two, it would be a vertex of degree two of a pendant triangle by
Lemma~\ref{lem:pendant}, and that triangle would contain $x$; but $y$ and $z$ are not adjacent to $r$. If
$r$ belongs to a pendant triangle, it is therefore its vertex of degree three, and $X$ consists of two triangles
joined by an edge and has no pins, which is excluded.
\end{proof}

\section{Removing a pendant triangle}\label{sec:deficit}

Let $\{x,y,z\}$ be a pendant triangle attached at $r$ through $x$. Let $D$ be the graph obtained by deleting it,
let $d=n-3$ be the number of vertices of $D$, and let $D^+$ be $D$ with an additional pin at $r$. The graph
$D$ is connected. If $x$ is white, then at most one of $y,z$ may be initially blue, so the triangle contributes
$1+2t$, and $r$ gets a pin. If $x$ is initially blue and $y,z$ are white, then $\omega(x)\ge2$ and the rest is $D$.
Therefore
\begin{equation}\label{eq:two}
 J_X\succeq(1+2t)J_{D^+}+tJ_D .
\end{equation}

\begin{lemma}\label{lem:B}
$X$ has at least two pins. Hence $X$ violates \textup{(A)}, and at least two vertices are pinned.
\end{lemma}
\begin{proof}
Suppose that $X$ has one pin. The total degree of $r$ in $D$ is at least two unless $r$ is a pinned vertex adjacent only to $x$
(Lemma~\ref{lem:attach}). In the exceptional case $d=1$, $J_D=1=C_1$ and $J_{D^+}=F=I_1$. In all other cases (B) and (A) apply to $D$ and
$D^+$. By \eqref{eq:two} and \eqref{eq:basic},
\[
 J_X\succeq(1+2t)I_d+tC_d\succeq(1+2t)I_d+tI_{d-1}=C_{d+3}=C_n .
\]
The equality holds for $d=1,2$ and then by the common recursion. This is a contradiction. The
last statement follows from Lemma~\ref{lem:simple}.
\end{proof}

\begin{lemma}\label{lem:concentrated}
Let $r$ be an attachment vertex. Then $r$ is pinned, or at least two components of $X-r$ contain pinned vertices.
\end{lemma}
\begin{proof}
Suppose that $r$ is pin-free and that all pinned vertices lie in one component of $X-r$. We use the notation above. Since there are at least two pinned vertices,
$d\ge3$. We first bound $E=J_{D-r}$, where no pins are added to $D-r$. Its total degrees are at least two. In
fact, only the neighbours of $r$ lose anything, and they lose one. A pinned neighbour adjacent only to $r$ would be a component of
$X-r$ containing just one pinned vertex, which is excluded. A pin-free neighbour of degree two would lie in a pendant triangle
containing $r$, contrary to Lemma~\ref{lem:attach}. All other neighbours of $r$ have total degree at least three. One component of $D-r$ contains
all pins, and the others may be entirely blue, so $E\succeq I_{d-1}$.

Let $U=J_{D^+}$ and $V=J_D$. The vertex $r$ has degree at least two in $D$, so by (A)
$\alpha=U-I_d$ and $\beta=V-I_d$ have nonnegative coefficients. Let $\cB$ be the family of all
$T\subseteq V(D)\setminus\{r\}$ such that $T\cup\{r\}$ is admissible in $D$, and let $b$ be its generating polynomial. Let $g$ be the
generating polynomial of the sets that lie in a stopped set of $D$ not containing $r$. Then
\begin{equation}\label{eq:VU}
 V\preceq g+(1+t)b,\qquad U\succeq g+t(E-b).
\end{equation}
The first relation is clear. For the second, note that $\cB$ is contained in the family $\cE$ of admissible sets of
$D-r$. Let $T\in\cE\setminus\cB$ and let $S\supseteq T$ be stopped in $D-r$. Since $S\cup\{r\}$ is not stopped in $D$, exactly
one edge leads from $r$ to a white vertex. In $D^+$ there are two, and $T\cup\{r\}$ is admissible in $D^+$. From \eqref{eq:VU} and
$V\succeq I_d$ we get
\begin{equation}\label{eq:alpha}
 \alpha+(1+2t)b\succeq tE\succeq tI_{d-1}.
\end{equation}

If $T\in\cB$, the triangle may be entirely blue together with $r$. Using at least two initially blue
vertices of the triangle, and $r$ initially blue or not, we get sets not counted in \eqref{eq:two}. So
\[
 J_X\succeq(1+2t)U+tV+t^2(3+t)(1+t)b .
\]
By \eqref{eq:threestep}, $I_n=I_{d+3}=(1+3t)I_d+t^3I_{d-3}$. Hence $J_X\succeq I_n$ follows from
\begin{equation}\label{eq:goal}
 (1+2t)\alpha+t\beta+t^2(3+t)(1+t)b\succeq t^3I_{d-3}.
\end{equation}

We compare the coefficients of $t^k$. The coefficient $\binom{d-k+1}{k-3}$ on the right-hand side is zero unless
$3\le k\le(d+4)/2$, which we assume. Write $\alpha_i,b_i$ for the coefficients of $\alpha$ and $b$. The family $\cB$ consists of subsets of a set with
$d-1$ elements and is closed under taking subsets. Counting pairs $T'\subset T$ in $\cB$ with $|T|=k-1$ and $|T'|=k-2$ gives
\[
 (k-1)\,b_{k-1}\le(d-k+1)\,b_{k-2}.
\]
Together with the coefficient of $t^{k-1}$ in \eqref{eq:alpha} this yields
\[
 \alpha_{k-1}+\left(2+\frac{d-k+1}{k-1}\right)b_{k-2}\ge[t^{k-2}]I_{d-1}=\binom{d-k+2}{k-2}.
\]
Multiply by
\[
 \rho=\binom{d-k+1}{k-3}\bigg/\binom{d-k+2}{k-2}=\frac{k-2}{d-k+2}.
\]
Since $2k\le d+4$, we have $\rho\le1$, and also $\rho\,\frac{d-k+1}{k-1}\le1$. Therefore
\[
 \alpha_{k-1}+3b_{k-2}\ge\binom{d-k+1}{k-3}.
\]
The coefficient of $t^k$ on the left-hand side of \eqref{eq:goal} is at least
$2\alpha_{k-1}+3b_{k-2}$. This proves \eqref{eq:goal}, a contradiction.
\end{proof}

\begin{lemma}\label{lem:branch}
Let $q$ be a vertex and let $H$ be a component of $X-q$ without pinned vertices.
\begin{itemize}
\item[(i)] $H$ contains no attachment vertex.
\item[(ii)] If $H$ is not a pendant triangle and $H'$ denotes $H$ with the pins obtained by fixing $q$ white, then $J_{H'}\succeq I_{|H|}$.
\item[(iii)] If $H$ is not a pendant triangle, then the total degree of $q$ in $X-H$ is at most one.
\end{itemize}
\end{lemma}
\begin{proof}
(i) If $s\in H$ is an attachment vertex, then $s$ is pin-free. The graph $X-H$ is connected and contains all pinned vertices, so
they lie in one component of $X-s$. This contradicts Lemma~\ref{lem:concentrated}.

(ii) If $H'$ has at least two pins, (A) applies. Suppose that $H'$ has one pin, and let $u$ be a
pin-free vertex of $H'$ of degree two. Then $u$ is not adjacent to $q$, so $u$ is pin-free of degree two in $X$ and lies in a pendant triangle, which is contained in $H$. By
(i) its attachment vertex is $q$. So $H$ is this triangle, which is excluded. Hence there is no such $u$, and (S) applies.

(iii) Suppose that the total degree of $q$ in $X-H$ is at least two. Then (A) applies to $X-H$, which is connected and contains all pins, and
gives $J_{X-H}\succeq I_{n-|H|}$. For every admissible set of $X-H$ choose a stopped set $S$
containing it. If $q\notin S$, it can be combined with the admissible sets of $H'$. If $q\in S$, then $H$ may be
entirely blue. In both cases the possible intersections with $H$ have a generating polynomial $\succeq I_{|H|}$. So
$J_X\succeq I_{n-|H|}I_{|H|}\succeq I_n$, a contradiction.
\end{proof}

\section{Several triangles at one vertex}\label{sec:several}

\begin{lemma}\label{lem:several}
Every attachment vertex is attached to exactly one pendant triangle.
\end{lemma}
\begin{proof}
Suppose that $\ell\ge2$ pendant triangles are attached at $r$. By Lemma~\ref{lem:branch}(iii), every other
component of $X-r$ contains a pinned vertex. Let $s_1,s_2,\dots$ be the sizes of these components, so that
$n=1+3\ell+\sum s_i$.

If $r$ is white, each pendant triangle contributes $C=1+3t$, and each other component has at
least two pins and contributes at least $I_{s_i}$. Let $r$ be initially blue. A component with one vertex is a pinned
vertex adjacent only to $r$ and contributes $1=C_1$. In a larger component the total degrees remain at least two, as in
the proof of Lemma~\ref{lem:concentrated}, so by (A) or (B) it contributes at least $C_{s_i}$. After choosing stopped
sets in these components, let $c$ be the number of edges, including a pin at $r$, from $r$ to white
vertices outside the pendant triangles. If $c\ne1$, all pendant triangles may be entirely blue. If $c=1$, one more white neighbour of $r$ is
enough. We may take the vertex of the first triangle adjacent to $r$ to be white and the other triangles entirely
blue; this gives $(1+2t)F^{3\ell-3}$. Or we may take this vertex initially blue, the first triangle entirely
blue, and proceed in the same way with the second triangle; this gives $tF^2(1+2t)F^{3\ell-6}$. These possibilities are disjoint, and their sum is
\[
 U_\ell=(1+2t)F^{3\ell-4}(F+t)=I_2^2F^{3\ell-4}.
\]
This is a lower bound for every value of $c$. Hence
\begin{equation}\label{eq:several}
 J_X\succeq C^\ell\prod_iI_{s_i}+tU_\ell\prod_iC_{s_i}.
\end{equation}

We show that the right-hand side is $\succeq I_n$. For each $i$, the difference of the two sides satisfies for
$s_i\ge3$ the recursion of $I$ and $C$, so it is enough to consider $s_i\in\{1,2\}$. Since $I_2=C_2$ and
$I_2I_a\succeq I_{a+2}$, components of size two may be dropped. If $h$ components of size one remain, we need
\begin{equation}\label{eq:M}
 M_{\ell,h}:=C^\ell F^h+tU_\ell\succeq I_{3\ell+h+1}\qquad(\ell\ge2,\ h\ge0).
\end{equation}

\emph{The cases $\ell=2,3$.} For $h\le\ell$ the coefficients of $M_{\ell,h}-I_{3\ell+h+1}$ of
$t^3,t^4,\dots$ are as follows; those of $1,t,t^2$ are zero.
\begin{center}
\begin{tabular}{ccl@{\qquad\qquad}ccl}
$\ell$&$h$&coefficients&$\ell$&$h$&coefficients\\ \hline
$2$&$0$&$3,11,4$&$3$&$0$&$5,35,79,61,24,4$\\
$2$&$1$&$2,7,4$&$3$&$1$&$4,27,64,60,24,4$\\
$2$&$2$&$2,6,3$&$3$&$2$&$4,25,56,54,24,4$\\
&&&$3$&$3$&$5,31,67,60,23,4$
\end{tabular}
\end{center}
Let $h\ge\ell$. As $CF=I_4$, we have $C^\ell F^h=I_4^\ell F^{h-\ell}\succeq I_{3\ell+h}$. So if $h$ is replaced by $h+1$, the
left-hand side of \eqref{eq:M} grows by $tC^\ell F^h\succeq tI_{3\ell+h}$, which is the growth of the right-hand side.

\emph{Induction on $\ell$ for $h\le1$.} Let $N=3\ell+h+1$. As $F^3-C=t^2(3+t)$ and $U_\ell\succeq I_{3\ell}\succeq I_{N-3}$,
\[
 M_{\ell+1,h}=C\,M_{\ell,h}+t^3(3+t)U_\ell\succeq C\,I_N+t^3I_{N-3}=I_{N+3}.
\]

\emph{Induction on $\ell$ for $h\ge2$.} We go from $\ell$ to $\ell+2$. Again let $N=3\ell+h+1$. From $I_2+t=C$ and
\[
 F^6-C\,I_2-tCF^2=4t^2+13t^3+12t^4+6t^5+t^6
\]
we obtain the first of the relations
\begin{gather*}
 M_{\ell+2,h}\succeq C\,I_2M_{\ell,h}+tCF^2M_{\ell,h-2},\\
 C\,I_2I_N+tCF^2I_{N-2}-I_{N+6}=t^5I_2I_{N-6}\qquad(N\ge6).
\end{gather*}
The second one is checked for $N=6,7$ and follows for larger $N$ by the recursion. Since
$M_{\ell,h}\succeq I_N$ and $M_{\ell,h-2}\succeq I_{N-2}$, we get
$M_{\ell+2,h}\succeq I_{N+6}$. This proves \eqref{eq:M}, and $J_X\succeq I_n$ is a contradiction.
\end{proof}

\section{A terminal attachment vertex}\label{sec:last}

Take a spanning tree of $X$ and its smallest subtree containing all attachment vertices. Let $r$ be a leaf of
this subtree, or the only attachment vertex. Then at most one component of $X-r$ contains other attachment vertices. Let
$\{x,y,z\}$ be the pendant triangle at $r$. Every other component of $X-r$ contains a pinned vertex: by Lemma~\ref{lem:concentrated}, if
$H$ is a component without one, then $r$ has in $X-H$ the edge to $x$ and also a pin or an edge to a component with a pinned vertex; as $H$ is not a pendant
triangle by Lemma~\ref{lem:several}, this contradicts Lemma~\ref{lem:branch}(iii).

\begin{lemma}\label{lem:leaves}
Let $H\ne\{x,y,z\}$ be a component of $X-r$ without attachment vertices. Then $H$ consists of one pinned
vertex, adjacent only to $r$.
\end{lemma}
\begin{proof}
A pendant triangle meeting $H$ does not contain $r$ by Lemma~\ref{lem:attach}, so it lies in $H$. Its attachment vertex is
not in $H$, so it is $r$, and the triangle is $\{x,y,z\}$ by Lemma~\ref{lem:several}, which is excluded. So no vertex of $H$ belongs to a
pendant triangle, and $H$ contains no vertex that is pin-free of degree two in $X$. In a spanning tree of the subgraph induced on
$H\cup\{r\}$ take the smallest subtree containing $r$ and all pinned vertices of $H$, and let $v\ne r$ be a leaf of it. Then $v$ is pinned.
Let $R$ be the component of $X-v$ containing $r$. It contains all pinned vertices except $v$. By
Lemma~\ref{lem:concentrated} there is a pinned vertex outside $H$.

Suppose first that $r$ is the only neighbour of $v$ in $R$. Then $H\cap R=\emptyset$: otherwise a path in $H$ from a
vertex of $H\cap R$ to $v$ would enter $v$ from a neighbour in $H\cap R$. So every component of $H-v$ is a component of $X-v$ without pinned vertices. It is not
a pendant triangle, and $v$ has a pin and the edge to $r$, contrary to Lemma~\ref{lem:branch}(iii). Hence $H=\{v\}$.

Otherwise choose a neighbour $w\in R$ of $v$ at maximum distance from $r$ in $R$. Then $w\ne r$ and $w\in H$.

If $v$ is white, then $R$ has a pin from $v$ and a pin at a vertex outside $H$, so (A) applies. The other components of
$X-v$ are contained in $H$ and have pins from $v$ and no pin-free vertex of degree two, so (A) or (S) applies. This gives $I_{n-1}$.

Let $v$ be initially blue and $w$ white, so that $\omega(v)\ge2$. By the choice of $w$, all neighbours of $v$ in $R-w$ lie in the
component $R_0$ of $R-w$ containing $r$. Also $R_0$ contains the components of $X-r$ other than $H$, so it has a pin at a vertex outside $H$ and a pin from $w$. The neighbours of $v$ in $R_0$ lose one from their total degree, which was at
least three: a pinned vertex adjacent only to $v$ is not in $R$, and a pin-free neighbour of degree two would lie in a pendant triangle
containing the pinned vertex $v$. So (A) applies to $R_0$. The other components of $R-w$ are contained in $H$, lose nothing and have pins from $w$, so (A) or (S)
applies. The components of $X-v$ other than $R$ have no pinned vertices and may be entirely blue. This gives $tI_{n-2}$. Altogether $J_X\succeq I_n$, a
contradiction.
\end{proof}

So $X-r$ consists of the pendant triangle, $h\ge0$ pinned vertices adjacent only to $r$, and
possibly one further component $K$, which contains the other attachment vertices and at least one pinned vertex. Let
$e\in\{0,1\}$ be the number of pins at $r$.

\begin{lemma}\label{lem:K}
Suppose that $K$ exists, and let $m=|K|$. Consider $K$ without pins from $r$. Then $J_K\succeq C_m$. Let $L$ be the
generating polynomial of the sets contained in a stopped set of $K$ that does not contain all neighbours of $r$ in $K$. Then
$L\succeq I_{m-2}$.
\end{lemma}
\begin{proof}
The component $K$ contains an attachment vertex. Its pendant triangle does not contain $r$ by Lemma~\ref{lem:attach}, so it lies in $K$ as
well, and $m\ge4$. As before, the total degrees in $K$ are at least two: a neighbour of $r$ in $K$ is not a pinned vertex adjacent only to $r$,
and it is not pin-free of degree two by Lemma~\ref{lem:attach}. So (A) or (B) gives $J_K\succeq C_m$.

Let $a\in K$ be pinned, and let $y'$ be a neighbour of $r$ in $K$ at maximum distance from $a$ in $K$. Let $y'$ be white. All other
neighbours of $r$ in $K$ lie in the component of $K-y'$ that contains $a$; if $a=y'$ there are none. If $a\ne y'$, that component has a pin at $a$ and one from
$y'$, so (A) applies. Let $P$ be another component of $K-y'$. It has a pin from $y'$ and no neighbour of $r$. If it contains a pinned vertex of $X$, then (A) applies.
Otherwise $P$ is a component of $X-y'$ without pinned vertices, and Lemma~\ref{lem:branch}(ii) gives the bound
$I_{|P|}$ unless $P$ is a pendant triangle. By Lemma~\ref{lem:several} this happens at most once, and then $P$
contributes $C_3\succeq I_2$. In total $L\succeq I_{m-2}$.
\end{proof}

\begin{proof}[End of the proof of Proposition~\ref{prop:boundary}]
Suppose that $K$ exists. Then $n=m+h+4$, and $h+e\ge1$ by Lemma~\ref{lem:concentrated}. If $r$ is white, the triangle contributes
$C$, each pinned vertex adjacent only to $r$ contributes $F$, and $K$ has at least two pins. This gives $CF^hI_m$. If $r$ is initially blue, let the $h$ pinned
vertices adjacent only to $r$ be white, so that $r$ has at least $h+e$ edges to white vertices.

If $h+e=1$, one more white neighbour is needed. If $x$ is white, the triangle contributes $1+2t=I_2$, and $K$ may be combined with
any of its stopped sets. For the sets counted in $L$, the triangle may be entirely blue. Hence
\begin{equation}\label{eq:nine}
 J_X\succeq CF^hI_m+t\bigl(I_2C_m+(F^3-I_2)I_{m-2}\bigr).
\end{equation}
If $h+e\ge2$, the triangle may always be entirely blue, and
\begin{equation}\label{eq:ten}
 J_X\succeq CF^hI_m+tF^3C_m .
\end{equation}
Since $C_m\succeq I_{m-1}\succeq I_{m-2}$, \eqref{eq:nine} holds in this case as well. We use \eqref{eq:nine} for $h\le1$ and \eqref{eq:ten} for
$h\ge2$. The differences of the right-hand sides and $I_{m+h+4}$ satisfy the recursion of $I$ in $m$ for $m\ge4$, so it is enough to consider the initial values $m=2,3$ of the
recursion, although $m\ge4$ in our situation. They are as follows.
\begin{center}
\begin{tabular}{cccc}
bound&$h$&$m=2$&$m=3$\\ \hline
\eqref{eq:nine}&$0$&$t^2+3t^3+t^4$&$t^2+3t^3+3t^4+t^5$\\
\eqref{eq:nine}&$1$&$t^2+3t^3$&$t^2+3t^3+2t^4+t^5$\\
\eqref{eq:ten}&$2$&$t^2+6t^3+8t^4+2t^5$&$t^2+6t^3+11t^4+5t^5$
\end{tabular}
\end{center}
If $h\ge2$ is replaced by $h+1$, the right-hand side of \eqref{eq:ten} grows by
$tCF^hI_m=tI_4F^{h-1}I_m\succeq tI_{m+h+3}$, which is the growth of $I_{m+h+4}$. So $J_X\succeq I_n$.

If $K$ does not exist, then $n=h+4$. There are exactly $h+e$ pinned vertices, so $h+e\ge2$ by Lemma~\ref{lem:B}, and $h\ge1$. In the same way
$J_X\succeq CF^h+tF^3$. For $h=1$ and $h=2$ the difference to $I_{h+4}$ is $2t^3+t^4$, and for larger $h$ we use the
same comparison of growth. So $J_X\succeq I_n$ in all cases. This contradicts the choice of $X$ and completes the
induction.
\end{proof}

\section{Formal verification}\label{sec:lean}

\begin{sloppypar}
Theorems~\ref{thm:main} and~\ref{thm:mindeg}, Corollary~\ref{cor:prob} and the formula for $z(P_n;k)$ in \eqref{eq:DP} have been
formalized in Lean~4 with Mathlib. The source is available at
\begin{center}
\url{https://github.com/YK-math/zero-forcing-path}
\end{center}
(commit \texttt{\CommitHash}), and this commit is registered in the Palomar registry as \mbox{\PalomarID}. The theorems are
\texttt{ZF.boyer\_\allowbreak conjecture}, \texttt{ZF.min\_\allowbreak two\_\allowbreak bound},
\texttt{ZF.curtis\_\allowbreak conjecture} and \texttt{ZF.path\_\allowbreak exact}. The formal proof
includes the boundary lemma and follows the same argument. The formulas with
binomial coefficients are stated additively, for example $z(G;k)+\binom{n-k}k\le\binom nk$. The proofs use only the standard axioms
\texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}, and contain no \texttt{sorry}; the file
\texttt{Challenge.lean} only lists the statements, with \texttt{sorry} in place of the proofs. The example in Section~\ref{sec:intro}, the
remarks on equality after Proposition~\ref{prop:boundary} and the account of the literature are not part of the formalization.
\end{sloppypar}

\section{Literature and production}\label{sec:production}

Conjecture, theorem and proposition numbers of \cite{Boyer,Curtis,MenonSingh,German} refer to the arXiv versions; the published versions were not
compared with them. Of \cite{Oh}, only the description of the archive was consulted. A limited search in December 2026
(arXiv, Zenodo, zbMATH Open, the Palomar registry, and the papers listed by Semantic Scholar as citing \cite{Boyer}, \cite{Curtis}, \cite{MenonSingh} or
\cite{German}) found no earlier proof of Theorem~\ref{thm:main} for all graphs. No claim of priority is made.

The mathematical argument, an informal note and the original Lean code were generated with the AI
system Astra~6.3 at the request of the author. Claude Opus~5.6 (Anthropic) checked the argument,
ported the Lean code to current versions of Lean and Mathlib, and wrote this paper from that
material. It also compared Theorem~\ref{thm:main} with direct counts for all graphs with at most seven vertices. No human expert has checked the work, and it has not been peer reviewed.

\end{document}